\documentclass[reqno]{amsart}
\usepackage[T1]{fontenc}
\usepackage{amsmath,amssymb,amsthm}
\usepackage[hidelinks]{hyperref}
\hypersetup{pdftitle={Normal structure, the Radon–Nikodým property and common fixed points for nonexpansive semigroups},
    pdfsubject={Contributor: Sławomir Borzdyński}}
\numberwithin{equation}{section}

\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{corollary}[theorem]{Corollary}
\theoremstyle{definition}
\newtheorem{definition}[theorem]{Definition}
\newtheorem{example}[theorem]{Example}
\theoremstyle{remark}
\newtheorem{remark}[theorem]{Remark}
\DeclareMathOperator{\Fix}{Fix}
\DeclareMathOperator{\diam}{diam}
\DeclareMathOperator{\dist}{dist}
\DeclareMathOperator{\Var}{Var}
\newcommand{\NSstar}{\mathrm{NS}_{*}}
\newcommand{\LeanRepo}{https://github.com/slawomir-borzdynski/nonexpansive-semigroups}
\newcommand{\LeanRevision}{7b86907878842615b3fcfd73c4bf350f2fc5bd84}
\ifdefined\NoLeanLinks\else
	\providecommand{\LeanURL}[2]{\LeanRepo/blob/\LeanRevision/Publication9/#1.lean\#L#2}
	\usepackage{tikz,accsupp}
	\usetikzlibrary{svg.path}
	\definecolor{LeanInk}{HTML}{070000}
	\definecolor{LeanTM}{HTML}{B7B7B7}
	\newsavebox{\LeanLogoBox}
	\AtBeginDocument{%
		\sbox{\LeanLogoBox}{%
			\BeginAccSupp{method=escape,ActualText=Lean}%
			\begin{tikzpicture}[xscale=.0098,yscale=-.0098]
				\fill[LeanInk] svg {M1517.43 741.036V213.551L1408.86 454.997C1408.84 455.039 1408.83 455.083 1408.81 455.125
					L1274.87 743.167C1273.07 747.025 1269.21 749.498 1264.96 749.509L1260.49 749.52
					C1256.21 749.53 1252.31 747.042 1250.51 743.153L1117.49 455.15L1003.5 211.702V738.556
					C1003.5 744.611 998.589 749.52 992.536 749.52H256.961C250.908 749.52 246.001 744.611 246 738.556
					V159.964C246 153.909 250.907 149 256.961 149C263.014 149 267.921 153.909 267.921 159.964V727.592
					H981.576V461.464H624.75C618.697 461.464 613.79 456.555 613.79 450.5
					C613.79 444.445 618.697 439.536 624.75 439.536H981.576V173.411H624.75
					C618.697 173.411 613.79 168.502 613.79 162.448C613.79 156.393 618.697 151.484 624.75 151.484
					H992.536L993.328 151.513C997.264 151.797 1000.77 154.185 1002.46 157.797L1134.38 439.536H1391.78
					L1518.39 157.951C1520.16 154.015 1524.07 151.484 1528.39 151.484H1530.82
					C1534.15 151.484 1537.29 152.993 1539.37 155.585L1985.08 710.904V159.964
					C1985.08 153.909 1989.99 149 1996.04 149C2002.09 149 2007 153.909 2007 159.964V739.041
					C2007 745.096 2002.09 750.005 1996.04 750.005H1993.6
					C1990.28 750.005 1987.14 748.496 1985.06 745.904L1539.35 190.581V741.036
					C1539.35 747.091 1534.44 752 1528.39 752C1522.33 752 1517.43 747.091 1517.43 741.036Z
					M1262.72 717.296L1381.68 461.464H1144.55L1262.72 717.296Z};
				\fill[LeanTM] svg {M2051.08 163.965V155.091H2092.89V163.965H2077.31V206H2066.67V163.965H2051.08Z}
					svg {M2099.78 155.091H2113.05L2127.07 189.295H2127.67L2141.69 155.091H2154.96V206H2144.52V172.864
					H2144.1L2130.92 205.751H2123.81L2110.64 172.74H2110.22V206H2099.78V155.091Z};
			\end{tikzpicture}%
			\EndAccSupp{}}}
\fi
\newcommand{\leanref}[3][Revision20261222/]{%
	\ifdefined\LeanURL
		\href{\LeanURL{#1#2}{#3}}{\usebox{\LeanLogoBox}}\enspace
	\fi\ignorespaces}

\begin{document}

\title[Common fixed points for nonexpansive semigroups]
{Normal structure, the Radon--Nikod\'ym property and common fixed points for nonexpansive semigroups}
\author[Contributor: S. Borzdyński]{\NoCaseChange{Contributor: Sławomir Borzdyński}}
\date{Revised draft, 27 December 2026}
\thanks{\textbf{AI disclosure.} The contributor guided the research and helped develop the proofs.
OpenAI Codex and Anthropic Claude generated proofs, text and Lean code.}

\begin{abstract}
Let a discrete left reversible semigroup act nonexpansively on a nonempty weakly compact convex subset $C$ of a real Banach space.
If the space has the Radon--Nikod\'ym property or Szlenk index at most $\omega$, the common fixed point set is nonempty.
There is a nonexpansive retraction onto it preserving every closed convex invariant subset of $C$.
We answer Goel's question for $c_0$ and obtain the same conclusion for $\ell_1(c_0)$, both under every equivalent norm.
More generally, suppose that on each piece of a countable cover of $C$ some action map factors through a finite product of weakly compact convex sets with the maximum norm.
Both maps in the factorization are nonexpansive and the second is affine.
The same conclusion holds if, in each factor, the closed span of each weakly convergent diametral sequence has either of the two properties above.
A common tree condition yields this result and passes to $\ell_p$-sums for $1\le p<\infty$.
An absolute norm preserves the resulting relative normal structure in finite sums if and only if it is strictly convex.
We extend the Goebel--Karlovitz lemma to asymptotically equivariant nets of maps into minimal sets.
We also characterize dentability by variation of piecewise affine curves.
In every nontrivial minimal set for a left reversible action, each point is the base of a nowhere differentiable Lipschitz loop.
\end{abstract}

\subjclass[2020]{Primary 47H10; Secondary 20M30, 43A07, 46B22}
\keywords{Common fixed point, left reversible semigroup, nonexpansive retraction, normal structure, Szlenk index, Radon--Nikod\'ym property}
\maketitle

\section{Introduction}

For commuting nonexpansive maps on a weakly compact convex set $C$, Bruck~\cite[Theorem~1 and Remark~3]{Bruck1974} obtained a common fixed point and a nonexpansive retraction onto the common fixed points under the fixed point and conditional fixed point properties.
He asked whether left reversibility suffices.
Lau~\cite[Open Problem~2]{Lau2010} singled out left amenable semigroups.
We obtain both conclusions for left reversible semigroups in spaces with the Radon--Nikod\'ym property (RNP) or Szlenk index at most $\omega$.
This includes all left amenable semigroups and all discrete groups, answering~\cite[Question~4]{Borz2026} on these domains.
For $c_0$ with any equivalent norm, Proposition~\ref{prop:aus} answers the first part of Goel's Open Question~10.2~\cite{Goel2026}.
We also obtain the retraction for spaces isomorphic to subspaces of $c_0$-sums of Schur spaces, extending Barroso's single-map result~\cite[Corollary~5.5]{Barroso2026}.

Earlier hypotheses include norm compactness and complete normal structure~\cite{Mitchell1970,HolmesLau1972}.
Lim obtained a common fixed point under normal structure~\cite[Corollary~3.2]{Lau2010}.
For weakly continuous maps Wi\'{s}nicki~\cite[Theorem~B]{Wisnicki2026b} obtained a common fixed point and a nonexpansive retraction.
See also~\cite{LauTakahashi2001,LaZh2018,LauZhang2020,Wi2020,Wisnicki2024,Wisnicki2026}.

Brodskii and Milman characterized normal structure by the absence of diametral sequences (see~\cite[Proposition~1]{Landes1984}).
We allow such sequences but impose a tree condition $(*)$ on their closed spans (Definition~\ref{def:trees} and Lemma~\ref{lem:flat-rnp}).
This gives a relative form of normal structure.
For finite sums with an absolute norm it passes from the coordinate projections to the set exactly when the norm is strictly convex (Proposition~\ref{prop:absolute-norms}).
For the maximum norm the retraction conclusion survives even when this geometric property fails (Example~\ref{ex:nsr}).

Goel~\cite[Theorem~1.1]{Goel2026} independently proved the common fixed point and retraction theorem in RNP spaces.
Both Goel~\cite[Sections~3--7]{Goel2026} and the present work use ultrafilters for nonsurjective maps and draw on ordered trees and finite switching in OpenAI's reflexive fixed point proof~\cite[Sections~4--5]{OpenAI2026} and its RNP extension~\cite[Sections~4--7]{ExactRNP2026}.
Our extension of the Goebel--Karlovitz lemma gives one family of ultrafilters that works simultaneously for all asymptotically equivariant nets of maps into the minimal set (Lemma~\ref{lem:profiles}).
A single increment then splits by telescoping (Lemma~\ref{lem:splitting}).
On a nontrivial minimal set for a left reversible action, flat distance profiles yield trees with distant leaves in every slice of a set of increments (Lemma~\ref{lem:increments}).
The argument localizes to any relatively norm-open part of the minimal set.
This allows the action map and all factors in Theorem~\ref{thm:main} to vary from one piece of a countable cover to another.
Example~\ref{ex:cover} shows that a finite cover need not suffice.

Section~\ref{sec:curves} characterizes dentability by variation of piecewise affine curves.
For curves in a closed convex set we relate stability in variation to the differentiability criterion of Goel~\cite[Proposition~B.1]{Goel2026}.
Finally, let $W$ be any nonempty relatively norm-open subset of a nontrivial minimal set for a left reversible action.
For each action map $T_d$, the closed convex hull of $T_d(W)$ fails relative normal structure and contains nowhere differentiable Lipschitz loops based at each of its points (Corollary~\ref{cor:minimal-loops}).

\ifdefined\LeanURL
\medskip
\noindent\textit{Formal verification.}
The \usebox{\LeanLogoBox} links lead to the corresponding Lean~4 declarations on \href{\LeanRepo/tree/\LeanRevision}{GitHub}.
For general absolute sums the proofs use the coordinate properties stated before Lemma~\ref{lem:sums}.
In Examples~\ref{ex:nsr} and~\ref{ex:cover} they take the set $K_0$ and its fixed point free map as input.
\fi

\subsection*{Where I stand}
The first version of this paper was very different.
In early November, working with AI, I found a way to adapt OpenAI's argument~\cite{OpenAI2026} to prove a common fixed point theorem for nonexpansive semigroup actions in Banach spaces with the RNP.
My first draft covered left amenable and two-sided reversible semigroups.

I started out following OpenAI's original tree construction, but I had a feeling there was a simpler, more general idea buried in there somewhere.
I suspected that some of the complexity was what Henry Cohn~\cite{Cohn2026} calls the \emph{technical debt} of AI-generated mathematics.
It took me a while to pay down some of that debt.

I also wanted to understand and check every step myself before publishing the paper.
I still do.
So I spent hours every day going over the equations one by one, rewriting sentences to make them easier to read and trying to keep the style consistent throughout.

By then I'd proved a common fixed point and retraction theorem for left reversible semigroups in the RNP setting.
I was just about ready to post the paper when I came across Goel's preprint.\footnote{As I write this (27 December 2026), \href{https://hexagonmath.org/users/user_f2dd750a-9f1f-4c84-b530-4f5e9b6ebce9}{Dave Goel's Hexagon profile} lists 455 submissions.
When I checked this morning, it listed 423.}
And there it was.
The very same result, already online.
In the space of a week, much the same thing happened with three other papers I'd been planning to write.

I still think those hours were well spent.
The trouble is, an AI-generated draft can go online the minute it's written.
It can take me weeks to turn that same draft into a paper I'd be happy to put my name to.

I don't blame anyone for this.
If anything, I owe a great deal to the AI revolution.
I don't do mathematics for a living.
It's a hobby, something I do after work.
And suddenly, with AI's help, I could finish arguments I'd been stuck on.
I'm glad I managed to get at least one paper out on my own terms---the one on elementary amenable groups~\cite{Borz2026}.

What I liked most was that I could work through a proof at my own pace and still have something new to share.
I didn't expect the very same revolution to take that away from me quite so soon.

My conversations with AI on all sorts of topics had turned up a number of results that seemed new and worth sharing.
Given the circumstances, I've decided to post them on Hexagon in the hope that somebody can use them.
I started those conversations, and more than once it took real work on my part to get the model on the right track.
Even so, I don't feel I can call myself the author of those results.
My understanding of them and their proofs is limited at best.

Much the same goes for parts of this paper in its current form.
I wanted it to have something new to say, so I asked the AI to include some generalizations we'd already come up with.
I'd been saving them for later, when I'd have time to work through them properly and write them up.
I understood the earlier version.
I'm not happy with how far this paper has drifted from the one I set out to write.

So here I am, publishing AI-generated work I don't fully understand.
I don't feel good about it.

I suppose my way out of this particular prisoner's dilemma is to stop playing for a while.
Once I've posted what I have so far, I'll take a break from mathematics and see how things play out.
In the meantime, I'll try using AI for something else.
Making comic books and learning languages, for instance.

\section{Preliminaries}
\label{sec:prelim}

All semigroups are nonempty and discrete.
A semigroup $S$ is \emph{left reversible} if $sS\cap tS\ne\varnothing$ for all $s,t\in S$, \emph{right reversible} if $Ss\cap St\ne\varnothing$ for all $s,t\in S$, and \emph{two-sided reversible} if both hold.
It is \emph{left} (\emph{right}) \emph{amenable} if some mean on $\ell^\infty(S;\mathbb R)$, that is, a positive linear functional $m$ with $m(1)=1$, is invariant under left (right) translations.
Left amenability implies left reversibility, since every principal right ideal has mean one.

For a nonempty subset $C$ of a real Banach space, a \emph{nonexpansive representation}, or \emph{action}, of $S$ on $C$ is a family of $1$-Lipschitz maps $T_s\colon C\to C$ with $T_sT_t=T_{st}$ for all $s,t\in S$.
We write $\Fix(T_s:s\in S)$ for its common fixed point set and call $M\subseteq C$ \emph{invariant} if $T_sM\subseteq M$ for all $s\in S$.
A \emph{nonexpansive retraction} of $C$ onto $M$ is a $1$-Lipschitz map $C\to M$ fixing $M$ pointwise.

A nonempty weakly compact convex invariant set $C$ is \emph{minimal} if it contains no proper nonempty closed convex invariant subset.
Then every continuous convex function $\Phi\colon C\to\mathbb R$ with $\Phi\circ T_s\le\Phi$ for all $s\in S$ is constant, since its sublevel sets are closed, convex and invariant.
By weak compactness, the \emph{Chebyshev radius} $\operatorname{rad}(C):=\min_{x\in C}\sup_{y\in C}\|x-y\|$ is attained at some $x\in C$, a \emph{Chebyshev center}.

\begin{lemma}\label{lem:convex}
	Let $K$ be a nonempty convex subset of a real vector space and $c\in\mathbb R$.
	\leanref{Convex}{14}\textup{(a)} If a family $\mathcal F$ of convex functions on $K$ is compact for pointwise convergence and $\max_{\varphi\in\mathcal F}\varphi(y)=c$ for every $y\in K$, then some $\varphi\in\mathcal F$ is identically $c$.
	\leanref{AffineLowerBound}{44}\textup{(b)} A convex function $\varphi$ on the affine hull of $K$ that equals $c$ on $K$ satisfies $\varphi\ge c$.
\end{lemma}

\begin{proof}
	(a) The sets $\{\varphi\in\mathcal F:\varphi(y)=c\}$, $y\in K$, are nonempty and compact.
	By convexity, a member attaining $c$ at an average of finitely many points attains $c$ at each of them, so these sets have the finite intersection property, and a common member is identically $c$.

	(b) Every point of the affine hull has the form $y=(1+t)y_1-ty_2$ with $y_1,y_2\in K$ and $t\ge0$, and then $c=\varphi(y_1)\le(\varphi(y)+tc)/(1+t)$.
\end{proof}

For a set $A$ we identify the Stone--\v{C}ech compactification $\beta A$ of the discrete space $A$ with the ultrafilters on $A$, and $\beta A'$ with those containing $A'\subseteq A$~\cite[Theorem~3.27]{HindmanStrauss}.
Each map $\varphi$ from $A$ into a compact Hausdorff space extends continuously to $\beta A$ by $\varphi(\omega)=\lim_{a\to\omega}\varphi(a)$~\cite[Corollary~3.49.1]{HindmanStrauss}.
For $F$ with relatively weakly compact range we use the weak limit $F(\omega)=\operatorname*{w-lim}_{a\to\omega}F(a)$.
For $\psi\colon A\to A$ the image ultrafilter $\psi\omega$ satisfies $\varphi(\psi\omega)=\lim_{a\to\omega}\varphi(\psi(a))$.

A \emph{slice} of a set $D$ in a real Banach space $X$ is a nonempty set $D\cap\{f>\alpha\}$ with $f\in X^*$ and $\alpha\in\mathbb R$.
The space $X$ has the \emph{Radon--Nikod\'ym property} (RNP) if every $X$-valued measure of bounded variation has a Bochner density with respect to its variation, or equivalently, if every nonempty bounded subset of $X$ is \emph{dentable}, that is, has slices of arbitrarily small diameter~\cite[Section~2.1 and Theorem~2.5]{Pisier}.

A \emph{tree of height $n$} in $X$ is a family $(x_\tau)$ indexed by the finite sequences $\tau$ of positive integers of length at most $n$ such that $x_{\tau k}\rightharpoonup x_\tau$ as $k\to\infty$ whenever $\tau$ has length less than $n$; here $\tau k$ is $\tau$ followed by $k$.
Its \emph{root} is $x_\varnothing$, its \emph{leaves} are the $x_\tau$ with $\tau$ of length $n$, and its \emph{steps} are the distances $\|x_{\tau k}-x_\tau\|$.
Passing to subsequences of the successors of each vertex gives a \emph{subtree} of the same height.
If the root lies in a weakly open set $V$, then by weak convergence some subtree has all its vertices in $V$; we say that the tree is \emph{pruned} into $V$.

\begin{definition}\label{def:trees}\leanref{Trees}{212}
	A real Banach space $X$ satisfies $(*)$ if for every nonempty bounded set $D\subseteq X$ and every $\epsilon>0$ there are a slice $D'$ of $D$ and $N\ge1$ with the following property.
	For every $n\ge N$, every tree of height $n$ in $D'$ with steps at most $1/n$ has a leaf at distance less than $\epsilon$ from its root.
\end{definition}

It suffices to test closed convex sets $D$, since every slice of $\overline{\operatorname{co}}\,D$ contains a slice of $D$.
The RNP implies $(*)$: take $D'$ of diameter less than $\epsilon$.
So does the slice point of continuity property (Slice PCP)~\cite[Definition~2.5]{BassetLancienProchazka2026}: it gives a slice $D'$ in which every point has a weak neighborhood $V$ with $\diam(D\cap V)<\epsilon$, and every tree in $D'$ can be pruned into such a neighborhood of its root.

\begin{lemma}\label{lem:permanence}
	\leanref{StarSeparable}{69}Property $(*)$ is separably determined and passes to isomorphic spaces, closed subspaces and finite products.
	\leanref{StarHalfSpaces}{89}Moreover, suppose that $(*)$ fails for a closed bounded convex set $D$ and some $\epsilon>0$.
	Then every nonempty intersection of $D$ with two open half-spaces contains, for arbitrarily large $n$, trees of height $n$ with steps at most $1/n$ and all leaves at distance at least $\epsilon/3$ from the root.
\end{lemma}

\begin{proof}
	\leanref{StarEmbeddings}{60}Closed subspaces of a space $X$ with $(*)$ inherit $(*)$, since functionals on $X$ restrict to them.
	For an isomorphism $J\colon Y\to X$ scaled so that $\|J\|\le1$, apply $(*)$ to images under $J$ with tolerance $\epsilon/(1+\|J^{-1}\|)$.

	Now suppose that $(*)$ fails for a closed bounded convex $D\subseteq X$ and $\epsilon>0$.
	For $N\ge1$ let $R_N$ be the set of roots of trees in $D$ of some height $n\ge N$ with steps at most $1/n$ and all leaves at distance at least $\epsilon$ from the root.
	Every slice of $D$ meets every $R_N$, so $D=\overline{\operatorname{co}}\,R_N$ by separation.
	Starting with one point, adjoin inductively for every chosen point $x$ and every $N$ countably many points of $R_N$ with $x$ in the closure of their convex hull, together with the vertices of their trees.
	The closed convex hull $D_0$ of the resulting countable set is the closed convex hull of the roots of these trees in $R_N$, for every $N$.
	Pruning these trees into slices shows that $(*)$ fails for $D_0$, and hence for its separable closed span.

	Let $D''$ be a nonempty intersection of $D$ with two open half-spaces $\{f_1>\alpha_1\}$ and $\{f_2>\alpha_2\}$.
	By Carath\'eodory's theorem applied to the values of $(f_1,f_2)$, it contains a convex combination of at most three points of $R_N$, one of weight $t\ge1/3$.
	Replacing this point by the vertices of its tree gives a tree with steps at most $t/n$ and leaves at distance at least $t\epsilon\ge\epsilon/3$ from its root, which lies in $D''$; prune it into $D''$.

	\leanref{StarProducts}{108}Let $X_1,X_2$ satisfy $(*)$, and equip $X_1\times X_2$ with the maximum norm and the coordinate projections $P_1,P_2$.
	If $(*)$ fails for a closed bounded convex $D\subseteq X_1\times X_2$ and $\epsilon>0$, apply $(*)$ with tolerance $\epsilon/3$ to $P_1D$, obtaining a slice $D_1'$, and then to $P_2(D\cap P_1^{-1}D_1')$, obtaining $D_2'$.
	By the second part, $D\cap P_1^{-1}D_1'\cap P_2^{-1}D_2'$ contains arbitrarily tall trees as above.
	Color each leaf by a coordinate $i$ in which it is at distance at least $\epsilon/3$ from the root.
	Keeping, from the leaves upwards, infinitely many successors with subtrees of one color gives a subtree with all leaves of one color $i$, whose image under $P_i$ contradicts the choice of $D_i'$.
\end{proof}

For a nonempty set $B$ in a Banach space put $V(B):=\overline{\operatorname{span}}(B-B)$.
For $b\in B$ we have $\overline{\operatorname{span}}\,B=V(B)+\mathbb Rb$, so by Lemma~\ref{lem:permanence} these two spaces satisfy $(*)$ simultaneously.
Every separable subspace of $V(B)$ lies in the closed span of countably many differences of points of $B$.
Thus if $V(B)$ fails $(*)$, so does $V(\{x_n:n\ge1\})$ for some sequence $(x_n)$ in $B$ by Lemma~\ref{lem:permanence}.
If $B$ is convex, replacing $x_n$ by $x_1+\theta_n(x_n-x_1)$ with $0<\theta_n\le1$ preserves this space, so we may take $x_n\to x_1$ with arbitrarily small diameter.
All this also holds for the RNP in place of $(*)$, since the RNP passes to closed subspaces and finite products and is separably determined~\cite[Corollary~2.8]{Pisier}.

\section{Distance profiles and increments}
\label{sec:profiles}

Throughout this section $(T_s)_{s\in S}$ is a nonexpansive representation of a left reversible semigroup $S$ on a minimal weakly compact convex set $C$.
We may adjoin a new identity $e$ with $T_e=\operatorname{id}_C$ since this preserves left reversibility, invariant sets and common fixed points.
We write $sx=T_sx$, extend this action to $\beta C$ as in Section~\ref{sec:prelim}, and put $r:=\operatorname{rad}(C)$ and $\Delta:=\diam C$.
We obtain flat distance profiles along ultrafilters, define increments, and show in Lemma~\ref{lem:increments} that trees of increments violate $(*)$ unless $r=0$.

To lift ultrafilters through the action, let $S$ act also on a set $A$, with $ea=a$, and consider nonempty sets $A_s\subseteq A$ satisfying
\begin{equation}\label{eq:sets}
	A_{st}\subseteq A_t,\qquad tA_{st}\subseteq A_s\qquad(s,t\in S).
\end{equation}

\begin{lemma}[Generalized Goebel--Karlovitz lemma]\label{lem:profiles}\leanref{AsymptoticProfiles}{98}
	Minimal families of nonempty compact sets $L_s\subseteq\beta A_s$ satisfying~\eqref{eq:sets} exist.
	Every such family satisfies $tL_{st}=L_s$ for all $s,t\in S$ and
	\begin{equation}\label{eq:profile}
		\rho_\omega(y):=\lim_{a\to\omega}\limsup_i\|\varphi_i(a)-y\|=r
		\qquad(\omega\in L_e,\ y\in C)
	\end{equation}
	simultaneously for all nets of maps $\varphi_i\colon A\to C$ such that $\|\varphi_i(sa)-T_s\varphi_i(a)\|\to0$ for every $s\in S$ and $a\in A$.
\end{lemma}

\begin{proof}
	Compactness and Zorn's lemma give minimal families inside $(\beta A_s)$, and $L_s=L_{se}\subseteq L_e$.

	Put $L'_s:=\bigcap_{u\in S}uL_{su}\subseteq L_s$.
	The compact sets $uL_{su}$ decrease along right multiples of $u$, since $vL_{suv}\subseteq L_{su}$, so left reversibility gives $L'_s\ne\varnothing$ and makes $tS$ cofinal for this order.
	Hence $tL'_{st}\subseteq\bigcap_u tuL_{stu}=L'_s$, while $L_{stu}\subseteq L_{tu}$ gives $L'_{st}\subseteq L'_t$, and minimality yields $L_s=L'_s\subseteq tL_{st}$.

	Fix such a net.
	The convex $1$-Lipschitz function $\Phi(y):=\max_{\omega\in L_e}\rho_\omega(y)$ is well defined by continuity in $\omega$.
	Asymptotic equivariance and nonexpansiveness give $\rho_{s\omega}(sy)\le\rho_\omega(y)$ for $\omega\in L_s$.
	Since $sL_s=L_e$, we have $\Phi\circ T_s\le\Phi$, so $\Phi$ is constant.
	At a Chebyshev center $\Phi\le r$.
	Conversely, fix $\omega\in L_e$ and take the weak $\omega$-limit $x$ of weak cluster points $x_a$ of $(\varphi_i(a))_i$.
	By weak lower semicontinuity $\|x-y\|\le\rho_\omega(y)\le\Phi(y)$ for every $y\in C$, so $\Phi\equiv r$.

	Consider the compact sets $K_s:=\{\omega\in L_s:\rho_{s\omega}\equiv r\}$.
	Lemma~\ref{lem:convex}(a), applied to the family $(\rho_\omega)_{\omega\in L_e}$, gives $K_e\ne\varnothing$, and hence $K_s\ne\varnothing$ since $sL_s=L_e$.
	For $\omega\in K_{st}$ we have $t\omega\in K_s$, and $r=\rho_{st\omega}(sy)\le\rho_{t\omega}(y)\le r$ for $y\in C$, so $\omega\in K_t$.
	Thus $(K_s)$ satisfies~\eqref{eq:sets}, and minimality gives $K_s=L_s$.
\end{proof}

\leanref[]{SemigroupAFPS}{14}For approximate fixed point sequences even left reversibility is unnecessary.
If $(x_n)$ in $C$ satisfies $\|T_sx_n-x_n\|\to0$ for every $s\in S$, then $y\mapsto\limsup_n\|x_n-y\|$ is nonincreasing under each $T_s$, hence constant and equal to $r$ by the same argument.
Applying this to every subsequence gives $\|x_n-y\|\to r$ for all $y\in C$.
\leanref[]{GoebelKarlovitz}{158}For a single map $T$, minimality gives $C=\overline{\operatorname{co}}\,T(C)$, so $T$ preserves the set of Chebyshev centers.
By minimality this set is $C$, whence $r=\Delta$, as in the classical Goebel--Karlovitz lemma~\cite[pp.~153--155]{Karlovitz1976}.

\leanref{Profiles}{183}From now on take $A=C$ and $\varphi_i=\operatorname{id}_C$, so $\rho_\omega(y)=\lim_{a\to\omega}\|a-y\|$.
By weak compactness and Zorn's lemma we now fix a minimal family of nonempty closed convex sets $A_s\subseteq C$ satisfying~\eqref{eq:sets}.
Henceforth $L_s$ denotes the union of the $s$-components of all minimal families of compact sets in Lemma~\ref{lem:profiles}.
The unions still satisfy $L_{st}\subseteq L_t$, $tL_{st}=L_s$ and~\eqref{eq:profile}.

We now fix $d\in S$ and $0<\lambda\le1$ and adapt the switching argument of~\cite[Sections~4--5]{OpenAI2026}.
Let $U$ be a $\lambda$-Lipschitz map from $C$ into a Banach space such that $B:=\overline{\operatorname{co}}\,U(C)$ is weakly compact and
\begin{equation}\label{eq:image-profile}
	\lim_{b\to\nu}\|U(b)-y\|=\lambda r\qquad(\nu\in L_d,\ y\in B).
\end{equation}
The inequality $\le$ always holds: for $y=U(x)$ it follows from~\eqref{eq:profile} since $L_d\subseteq L_e$, and it extends to $B$ since the left side is convex and continuous in $y$.
The basic example is $U=T_dh$ for a homothety $h(x)=(1-\lambda)c+\lambda x$ with $c\in C$: then $B\subseteq C$ and $\|U(b)-y\|\ge\|T_db-y\|-(1-\lambda)\|b-c\|$, which tends to $\lambda r$ as $b\to\nu$ by~\eqref{eq:profile}, since $\nu,d\nu\in L_e$.

\begin{definition}\label{def:increments}\leanref{Increments}{38}
	Put $E_0:=V(B)$.
	For $s\in S$ let $\mathcal Q_s$ be the set of maps $Q\colon C\to E_0$ of the form
	\begin{equation}\label{eq:increment}
		Q(x)=\operatorname*{w-lim}_{a\to\omega}F_a(x)\qquad(x\in C),
	\end{equation}
	where $\omega\in L_e$ and the $F_a$, $a\in C$, are nonexpansive maps of $C$ into a common weakly compact set $K\subseteq E_0$ with $F_a(a)=0$, such that
	\begin{equation}\label{eq:escape}
		\lim_{b\to\nu}\|Q(b)-z\|\ge r
		\qquad(\nu\in L_s,\ z\in E_0).
	\end{equation}
	We call~\eqref{eq:increment} a \emph{representation} of $Q$.
\end{definition}

Each $Q\in\mathcal Q_s$ is nonexpansive with values in $K$, and $\|Q(x)\|\le\lim_{a\to\omega}\|x-a\|=r$ by weak lower semicontinuity and~\eqref{eq:profile}.
We will use
\begin{equation}\label{eq:increments-action}
	\mathcal Q_d\ne\varnothing,\qquad
	\mathcal Q_t\cup\mathcal Q_sT_t\subseteq\mathcal Q_{st}\qquad(s,t\in S).
\end{equation}
For the first assertion take $F_a(x)=(U(x)-U(a))/\lambda$ with values in $K=(B-B)/\lambda$ and any $\omega\in L_e$, so that $Q(x)=(U(x)-U(\omega))/\lambda$.
By Lemma~\ref{lem:convex}(b) and continuity, the convex function $y\mapsto\lim_{b\to\nu}\|U(b)-y\|$ is at least $\lambda r$ on the closed affine hull $U(\omega)+E_0$ of $B$.
Evaluating it at $y=U(\omega)+\lambda z$ gives~\eqref{eq:escape}.

The inclusion $\mathcal Q_t\subseteq\mathcal Q_{st}$ follows from $L_{st}\subseteq L_t$.
For $Q\in\mathcal Q_s$ with representation~\eqref{eq:increment}, choose $\omega'\in L_t$ with $t\omega'=\omega$, using $tL_t=L_e$; then $F_{ta}T_t$ and $\omega'$ represent $QT_t$, which satisfies~\eqref{eq:escape} for $\nu\in L_{st}$ since $t\nu\in L_s$.

The next lemma splits the increment of a convex combination into increments of its points.
Once the representation and weights are fixed, the map $Q_i$ depends only on the preceding points.

\begin{lemma}[Splitting an increment]\label{lem:splitting}\leanref{Splitting}{359}
	Fix a representation~\eqref{eq:increment} of $Q\in\mathcal Q_s$.
	For every convex combination of points $x_1,\ldots,x_n\in C$ with weights $\lambda_1,\ldots,\lambda_n$ we have
	\begin{equation}\label{eq:splitting}
		Q\Bigl(\sum_{i=1}^n\lambda_ix_i\Bigr)=\sum_{i=1}^n\lambda_iQ_i(x_i)
	\end{equation}
	for some $Q_i\in\mathcal Q_s$ depending only on the representation, $\lambda_1,\ldots,\lambda_i$ and $x_1,\ldots,x_{i-1}$.
	For fixed $x_1,\ldots,x_{i-1}$, the map $\lambda_iQ_i$ depends continuously on $\lambda_1,\ldots,\lambda_i$ in the uniform norm.
\end{lemma}

\begin{proof}
	For $0\le i\le n$ and $a\in C$ put
	$$
		u_i^a:=a+\sum_{j\le i}\lambda_j(x_j-a),\qquad
		z_i:=\operatorname*{w-lim}_{a\to\omega}F_a(u_i^a).
	$$
	Take $Q_i=Q$ if $\lambda_i=0$.
	Otherwise define $Q_i$ by replacing $F_a$ in~\eqref{eq:increment} by
	$$
		y\mapsto\lambda_i^{-1}\bigl(F_a(u_{i-1}^a+\lambda_i(y-a))-F_a(u_{i-1}^a)\bigr).
	$$
	These maps vanish at $a$ and are nonexpansive into $(K-K)/\lambda_i$; before division by $\lambda_i$ they are uniformly Lipschitz in the weights, also at $\lambda_i=0$.
	Summing $\lambda_iQ_i(x_i)=z_i-z_{i-1}$ gives~\eqref{eq:splitting}.

	It remains to verify~\eqref{eq:escape} for $Q_i$ when $\lambda_i>0$.
	Comparing the arguments $b$ and $u_{i-1}^a+\lambda_i(b-a)$ of $F_a$ gives, by~\eqref{eq:profile} and weak lower semicontinuity,
	$$
		\|Q(b)-z_{i-1}-\lambda_iQ_i(b)\|
		\le\sum_{j<i}\lambda_j\|b-x_j\|+\Bigl(1-\sum_{j\le i}\lambda_j\Bigr)r.
	$$
	Along $\nu\in L_s$ the right side tends to $(1-\lambda_i)r$ by~\eqref{eq:profile}.
	Hence~\eqref{eq:escape} for $Q$ at $z_{i-1}+\lambda_iz$ gives~\eqref{eq:escape} for $Q_i$ at $z$.
\end{proof}

The following selection lemma is motivated by~\cite[Lemma~3.5]{OpenAI2026} and~\cite[Section~5.2]{ExactRNP2026}.

\begin{lemma}[Weakly convergent selections]\label{lem:adaptive-selection}\leanref{AdaptiveSelection}{181}
	Let $\nu$ be an ultrafilter on a weakly compact subset $K$ of a Banach space, with weak limit $x$.
	Suppose that for each $i\ge1$ and all $b_1,\ldots,b_{i-1}\in K$ a set $H_i(b_1,\ldots,b_{i-1})\in\nu$ is given.
	Then there are $b_i\in H_i(b_1,\ldots,b_{i-1})$, $i\ge1$, with $b_i\rightharpoonup x$.
\end{lemma}

\begin{proof}
	Choose $b_1\in H_1$.
	Given $b_1,\ldots,b_i$, choose a finite nonempty set $\Gamma_i$ in the dual unit ball with $\|v\|\le2\max_{f\in\Gamma_i}|f(v)|$ on the finite-dimensional span of $b_1-x,\ldots,b_i-x$.
	Since $\nu$ converges weakly to $x$, we can choose $b_{i+1}\in H_{i+1}(b_1,\ldots,b_i)$ with $|f(b_{i+1}-x)|<2^{-i-1}$ for all $f\in\Gamma_1\cup\dots\cup\Gamma_i$.
	A weak cluster point $v$ of $(b_i-x)$ lies in the closed span of $\{b_j-x:j\ge1\}$, which $\bigcup_j\Gamma_j$ norms up to the factor $2$, and $f(v)=0$ for all these $f$.
	Thus $v=0$, and $b_i\rightharpoonup x$ by weak compactness.
\end{proof}

We now use ultrafilters to construct arbitrarily tall trees of increments whose leaves stay away from the root.

\begin{lemma}[Trees of increments]\label{lem:increments}\leanref{TreesOfIncrements}{60}
	If $r>0$, then $E_0=V(B)$ fails $(*)$.
\end{lemma}

\begin{proof}
	Suppose that $E_0$ satisfies $(*)$.

	\emph{Step 1: trees along ultrafilters.}
	We choose inductively minimal compact families $(L_s^n)_{s\in S}$ as in Lemma~\ref{lem:profiles} such that for every $s\in S$ and every finite list $\ell$ of $n$-Lipschitz maps $F\colon C\to E_0$ with relatively weakly compact ranges some $\nu\in L_s^n$ satisfies
	\begin{equation}\label{eq:trees}
		F(\nu)\text{ is the root of a tree of height }n\text{ with leaves in }F(H)
		\qquad(F\in\ell,\ H\in\nu),
	\end{equation}
	where the trees have steps at most $3\Delta$.
	For $n=0$ the maps are constant and any minimal family works.

	Given $(L_s^n)$ and a finite list $\ell$ of $(n+1)$-Lipschitz maps let $\Pi_s(\ell)$ consist of the pairs $(\eta,\nu)\in\beta A_s\times L_s^n$ such that $\eta$ satisfies~\eqref{eq:trees} for height $n$ and $\|F(\eta)-F(\nu)\|\le\Delta$ for all $F\in\ell$.
	For $c\in A_s$ put $h(x)=(nx+c)/(n+1)$.
	Then $h(A_s)\subseteq A_s$, each $Fh$ is $n$-Lipschitz and $\|Fh-F\|_\infty\le\Delta$.
	Applying~\eqref{eq:trees} to the $Fh$ gives $(h\nu,\nu)\in\Pi_s(\ell)$ since $h^{-1}H\in\nu$ for $H\in h\nu$.
	As $\ell$ grows, the closures of $\Pi_s(\ell)$ decrease to nonempty compact sets $\Pi_s$, which satisfy~\eqref{eq:sets} for the diagonal action, since $\ell$ may be replaced by $(FT_t)_{F\in\ell}$ and $T_t^{-1}H\in\eta$ for $H\in t\eta$.
	Both projections of a minimal family inside $(\Pi_s)$ are minimal, since a smaller family would pull back.
	So the second projection is $(L_s^n)$, and we let the first be $(L_s^{n+1})$.

	To verify~\eqref{eq:trees} for $n+1$, fix $s$ and $\ell$.
	Since the weakly compact set $\{(F(\mu))_{F\in\ell}:\mu\in L_s^n\}$ is dentable~\cite[p.~50]{Pisier} and $\mu\mapsto F(\mu)$ is weakly continuous, there is $\nu\in L_s^n$ with $\|F(\mu)-F(\nu)\|\le\Delta$ for all $F\in\ell$ and all $\mu$ in a neighborhood of $\nu$ in $L_s^n$.
	Lift $\nu$ to $(\eta,\nu)$ in the minimal family and approximate it by a net $(\eta_i,\nu_i)$ in $\Pi_s(\ell)$.
	Then $\|F(\eta)-F(\nu)\|\le\Delta$ by weak lower semicontinuity, so eventually $\|F(\eta_i)-F(\eta)\|\le3\Delta$, and for $H\in\eta$ eventually $H\in\eta_i$, so that $F(\eta_i)$ is the root of a tree of height $n$ with leaves in $F(H)$.
	By Lemma~\ref{lem:adaptive-selection}, applied to an ultrafilter containing the tails of $(F(\eta_i))$, a sequence of these roots converges weakly to $F(\eta)$; it forms the first level of the required tree of height $n+1$, and $\eta\in L_s^{n+1}$.

	\emph{Step 2: a slice.}
	The closed convex hull $D$ of $\bigcup_{s\in S}\bigcup_{Q\in\mathcal Q_s}Q(A_s)$ is nonempty by~\eqref{eq:increments-action} and bounded by $r$.
	Apply $(*)$ to $D/(3\Delta)$ with tolerance $r/(6\Delta)$.
	Rescaling gives a slice $D\cap\{g>0\}$ and $n\ge1$ such that every tree of height $n$ in this slice with steps at most $3\Delta/n$ has a leaf within $r/2$ of its root.
	Here $g$ is weakly continuous and affine on $E_0$, normalized by $\sup_D g=1$.

	For $s\in S$ let $G_s$ be the set of $x\in A_s$ with $g(Q(x))\le1/2$ for all $Q\in\mathcal Q_s$.
	These sets are closed by continuity and convex by~\eqref{eq:splitting}, satisfy~\eqref{eq:sets} by~\eqref{eq:increments-action}, and are not all equal to $A_s$, since $\sup_Dg=1$.
	By minimality of $(A_s)$ we can fix $s$ with $G_s=\varnothing$.

	\emph{Step 3: the contradiction.}
	For a finite list of maps $nQ$ with $Q\in\mathcal Q_s$, choose $\nu\in L_s^n$ as in~\eqref{eq:trees}.
	By~\eqref{eq:escape}, the set $H=\{b\in A_s:\|Q(b)-Q(\nu)\|>r/2\}$ belongs to $\nu$ for each such $Q$.
	Dividing by $n$ gives a tree of height $n$ rooted at $Q(\nu)$ with steps at most $3\Delta/n$ and leaves in $Q(H)\subseteq D$.
	All vertices lie in $D$ by weak closedness.
	If $g(Q(\nu))>0$, pruning it into $D\cap\{g>0\}$ would contradict Step~2, so $g(Q(\nu))\le0$ for all $Q$ in the list.
	By continuity in $\nu$ and compactness of $L_s^n$, some $\nu\in L_s^n$ satisfies $g(Q(\nu))\le0$ for all $Q\in\mathcal Q_s$.

	Let $x\in A_s$ be the weak limit of $\nu$.
	Since $G_s=\varnothing$, fix a representation of some $Q\in\mathcal Q_s$ with $g(Q(x))>1/2$.
	Given $b_1,\ldots,b_{i-1}$, the maps $Q_i\in\mathcal Q_s$ in~\eqref{eq:splitting} satisfy $g(Q_i(\nu))\le0$.
	By uniform continuity in the weights (Lemma~\ref{lem:splitting}) and compactness of the simplex, a single $H_i\in\nu$ satisfies
	$$
		\lambda_ig(Q_i(b))<2^{-i-1}
		\qquad\Bigl(b\in H_i,\ \lambda_j\ge0,\ \sum_{j\le i}\lambda_j\le1\Bigr).
	$$
	By Lemma~\ref{lem:adaptive-selection} choose $b_i\in H_i$ with $b_i\rightharpoonup x$.
	Since $g$ is affine, \eqref{eq:splitting} gives $g\circ Q<1/2$ on $\operatorname{co}\{b_i:i\ge1\}$, so $g(Q(x))\le1/2$ by Mazur's theorem, a contradiction.
\end{proof}

\section{Common fixed points}
\label{sec:main}

We now turn Lemma~\ref{lem:increments} into a fixed point theorem under a weakening of normal structure.

A point $x\in B$ is \emph{diametral} in $B$ if $\sup_{y\in B}\|x-y\|=\diam B$.
A closed bounded convex set has \emph{normal structure} if each of its closed convex subsets of positive diameter contains a nondiametral point.
A Banach space has \emph{weak normal structure} if all its weakly compact convex subsets have normal structure.

\begin{definition}\label{def:nsr}\leanref{NormalStructure}{28}
	A bounded convex set $A$ has \emph{normal structure relative to $(*)$}, denoted by $\NSstar$, if $V(B)$ satisfies $(*)$ for every nonempty closed convex set $B\subseteq A$ all of whose points are diametral in $B$.
\end{definition}

A bounded nonconstant sequence $(x_n)$ is \emph{diametral} (see~\cite[Proposition~1 (NS3)]{Landes1984}) if
$$
	\dist(x_{n+1},\operatorname{co}\{x_1,\ldots,x_n\})\to\diam\{x_n:n\ge1\}.
$$
A set $B$ admits a \emph{flat distance profile} of value $r\ge0$ along $\omega\in\beta B$ if $\lim_{a\to\omega}\|a-y\|=r$ for every $y\in B$.

\begin{lemma}\label{lem:flat-rnp}\leanref{NormalStructureEquivalences}{86}
	A bounded convex set $A$ has $\NSstar$ if and only if $V(B)$ satisfies $(*)$ for every nonempty closed convex set $B\subseteq A$ admitting a flat distance profile.
	If $A$ is weakly compact, this is equivalent to $(*)$ for the closed span of every diametral sequence in $A$, and it suffices to test weakly convergent diametral sequences.
\end{lemma}

\begin{proof}
	If all points of $B$ are diametral, the functions $y\mapsto\lim_{a\to\omega}\|a-y\|$, $\omega\in\beta B$, form a compact family whose pointwise maximum is $\diam B$.
	By Lemma~\ref{lem:convex}(a), one of them is constant, so $B$ has a flat profile.
	For a diametral sequence $(x_n)$ in $A$ with closed convex hull $K$, density of finite convex combinations gives $\|x_n-y\|\to\diam K$ for every $y\in K$.
	Thus every point of $K$ is diametral in $K$.
	If $A$ is closed, then $K\subseteq A$, so $\NSstar$ implies the sequence condition.

	Conversely, suppose that a nonempty closed convex set $B\subseteq A$ has a flat profile of value $r$ along $\omega$ and that $V(B)$ fails $(*)$.
	Then $r\ge\diam B/2>0$.
	Choose a norm-convergent sequence in $B$ as in Section~\ref{sec:prelim} so that its closed convex hull $H_0$ has diameter less than $r$ and $V(H_0)$ fails $(*)$.
	Then $H_0$ is compact.
	At step $n$, given $q_n\in H_0$ and $t_n>0$, put $h_n(a)=(a+t_nq_n)/(1+t_n)$.
	By equicontinuity, the functions $y\mapsto\|a-y\|$ converge along $\omega$ uniformly on compact sets.
	Their limit equals $r$ on $B$ and is at least $r$ on its affine hull by Lemma~\ref{lem:convex}(b).
	Evaluating this limit at $(1+t_n)y-t_nq_n$ and using convexity for the upper bound, we obtain uniformly for $y\in H_{n-1}$
	$$
		(1-t_n)r<\frac{r}{1+t_n}
		\le\lim_{a\to\omega}\|h_n(a)-y\|
		\le\frac{r+t_n\diam H_{n-1}}{1+t_n}<r.
	$$
	Thus on a single member of $\omega$ we have $(1-t_n)r<\|h_n(a)-y\|<r$ for every $y\in H_{n-1}$.
	Choose $a_n$ there and put $x_n=h_n(a_n)$.
	Then $H_n:=\operatorname{co}(H_{n-1}\cup\{x_n\})$ is compact of diameter less than $r$.
	If $t_n\to0$, then $(x_n)$ is diametral and every point of $\overline{\bigcup_nH_n}\subseteq B$ is diametral in this set by density.
	Taking $t_n=1/n$ disproves $\NSstar$, since this set contains $H_0$.

	If $A$ is weakly compact, let $u$ be the weak limit of $\omega$ and put $Y_0=\mathbb R u$.
	Before choosing $a_n$, take $q_n\in H_0$ attaining $t_n:=\max_{q\in H_0}\dist(q,Y_{n-1})$.
	Here $t_n>0$ since $V(H_0)$ is infinite-dimensional.
	After choosing $a_n$, put $Y_n=Y_{n-1}+\mathbb R x_n$.
	Since the constraint on $a_n$ depends only on earlier choices, Lemma~\ref{lem:adaptive-selection} allows us to choose $a_n\rightharpoonup u$.
	If $t_n\downarrow t>0$, pass to a subsequence with $q_n\to q$.
	Then $(1+t_n)x_n-u\rightharpoonup tq$, so $q\in\overline{\bigcup_nY_n}$, contradicting $\dist(q_n,Y_{n-1})=t_n\to t$.
	Thus $t_n\to0$, so $H_0\subseteq\overline{\bigcup_nY_n}$ and $x_n\rightharpoonup u$.
	The closed span of $(x_n)$ therefore contains $u$ and hence $H_0$, so it fails $(*)$.
\end{proof}

On finite products we use the maximum norm.
In the next theorem the sets of the cover need not be invariant.

\begin{theorem}\label{thm:main}\leanref{ProductFactors}{176}
	Let $(T_s)_{s\in S}$ be a nonexpansive representation of a left reversible semigroup $S$ on a nonempty weakly compact convex subset $C$ of a real Banach space $E$.
	Suppose that $C$ is a countable union of sets $A$ on each of which some $T_d$ factors as
	$$
		A\xrightarrow{W}B_1\times\cdots\times B_m\xrightarrow{L}E,\qquad T_d|_A=LW,
	$$
	where $m\ge1$, both maps are nonexpansive, $L$ is affine and $B_1,\ldots,B_m$ are weakly compact convex sets with $\NSstar$, possibly in different real Banach spaces.
	Here $d\in S$, $m$ and the sets $B_i$ may depend on $A$.
	Then $\Fix(T_s:s\in S)$ is nonempty and there is a nonexpansive retraction of $C$ onto it preserving every closed convex invariant subset of $C$.
\end{theorem}

\begin{proof}
	Following Bruck~\cite[p.~66]{Bruck1974}, let $\mathcal P$ be the convex semigroup of nonexpansive self-maps of $C$ preserving all closed convex invariant subsets.
	It contains the $T_s$ and is compact for pointwise weak convergence by Tychonoff's theorem and weak lower semicontinuity of the norm.
	By Zorn's lemma choose a minimal nonempty compact left ideal $J$ of $\mathcal P$.
	For $R\in J$ the compact left ideal $\mathcal PR$ equals $J$, so for $x\in C$ the set $C_0:=Jx$ is weakly compact and equals $\mathcal Py$ for every $y\in C_0$.
	Hence $C_0$ is convex, invariant and minimal, since every closed convex invariant set containing $y$ contains $\mathcal Py$.

	Extending $W$ by continuity, we may assume that each $A$ is closed, and by Baire's theorem applied to $C_0$ some $A$ contains $h(C_0)$ for a homothety $h(x)=(1-\lambda)c+\lambda x$ with $c\in C_0$ and $0<\lambda\le1$.
	Apply Section~\ref{sec:profiles} to $C_0$ with $r=\operatorname{rad}(C_0)$ and $U=Wh$.
	We write $K=\overline{\operatorname{co}}\,U(C_0)\subseteq\prod_iB_i$ for the weakly compact set denoted there by $B$.
	The inequality $\ge$ in~\eqref{eq:image-profile} follows from that for $LU=T_dh$, since $L$ is affine and nonexpansive and $L(K)\subseteq\overline{\operatorname{co}}\,T_dh(C_0)$.

	Let $P_i$ be the coordinate projections and $P$ the projection onto those coordinates $i$ for which $V(P_iK)$ satisfies $(*)$.
	For each $\nu\in L_d$ the convex functions $y\mapsto\lim_{b\to\nu}\|P_i(U(b)-y)\|$ on $K$ have pointwise maximum $\lambda r$.
	By Lemma~\ref{lem:convex}(a) one of them is constant, so $P_iK$ has a flat profile and $P$ retains the coordinate $i$ by Lemma~\ref{lem:flat-rnp}.
	Hence $PU$ still satisfies~\eqref{eq:image-profile}, and $V(PK)$ satisfies $(*)$ by Lemma~\ref{lem:permanence}.
	Lemma~\ref{lem:increments}, applied to $PU$, shows that $C_0$ is a singleton.
	Thus every $R\in J$ maps $C$ into $\Fix(T_s:s\in S)$, and by definition of $\mathcal P$ it preserves every closed convex invariant subset; in particular it fixes every common fixed point.
\end{proof}

We use the following equivalent formulation of~\cite[Definition~3.1]{Borz2026} (see Remark~\ref{rem:retracts} for the lifting argument).
A nonempty set $C$ has property $\mathcal{RF}_0(\mathcal B)$ for a class $\mathcal B$ of semigroups if every nonexpansive representation on $C$ of a semigroup in $\mathcal B$ admits a nonexpansive retraction onto its common fixed point set.
We write $\mathcal{RF}^{\mathrm{inv}}_0(\mathcal B)$ if the retraction can be chosen to preserve every closed convex invariant subset, and $\mathcal{LR}$ for the class of left reversible semigroups.

\begin{corollary}\label{cor:lr}\leanref{NormalRetraction}{66}
	Every nonempty weakly compact convex set $C$ with $\NSstar$ has property $\mathcal{RF}^{\mathrm{inv}}_0(\mathcal{LR})$.
	This holds in particular if $C$ has normal structure or lies in a space satisfying $(*)$.
\end{corollary}

\begin{proof}
	Apply Theorem~\ref{thm:main} with $A=B_1=C$, $m=1$, $W=T_d$ for any $d\in S$, and $L$ the inclusion.
\end{proof}

\leanref{NormalRetraction}{81}More generally, it suffices that $\overline{\operatorname{co}}\,T_d(C)$ has $\NSstar$ for some $d\in S$.
For RNP spaces, Corollary~\ref{cor:lr} recovers~\cite[Theorem~1.1]{ExactRNP2026} for a single map.
For elementary amenable groups compare~\cite[Corollary~3.13]{Borz2026} under the hereditary fixed point property.

\begin{remark}[Actions on retracts]\label{rem:retracts}\leanref{ProductRetracts}{37}
	Theorem~\ref{thm:main} extends to representations and covers on a nonexpansive retract $C'$ of $C$.
	As in~\cite{Borz2026}, lift $T_s$ to $T_sR$ by a nonexpansive retraction $R\colon C\to C'$ and replace $A$ and $W$ by $R^{-1}(A)$ and $WR$.
	Since $RT_t=T_t$, this is a representation on $C$ with the same common fixed points, and we restrict the resulting retraction to $C'$.
\end{remark}

\begin{remark}[Right amenability]\leanref{ProductRetracts}{56}
	If $S$ has a right invariant mean $m$, the retraction $P$ of $C$ obtained in Remark~\ref{rem:retracts} can be chosen with $T_sP=PT_sR=P$ for all $s\in S$.
	Following~\cite[Theorem~4.3]{Saeidi2012} and~\cite[Corollary~3.12]{Borz2026}, approximate $m$ weak$^*$ by convex combinations of point evaluations, using separation.
	The corresponding convex combinations of the maps $T_sR$ have a pointwise weak cluster point $U_m$ in $\mathcal P$ for the lifted representation.
	Then $x^*(U_mx)=m(s\mapsto x^*(T_sRx))$ for every $x^*\in E^*$, so $U_mT_sR=U_m$.
	Since $U_m$ fixes every common fixed point, we may take $P=P_0U_m$ with $P_0$ as in Remark~\ref{rem:retracts}.
	For $C'=C$ compare~\cite[Theorem~1.4(2)]{Goel2026}.
\end{remark}

\subsection*{Szlenk index at most \texorpdfstring{$\omega$}{omega}}
For stronger branch estimates see~\cite[Theorems~3.3 and~3.5]{CauseyFovelleLancien}.
We give a direct argument (compare~\cite[Theorem~4.1 and Lemma~4.3]{GodefroyKaltonLancien2001}).

\begin{proposition}\label{prop:aus}\leanref{SzlenkTrees}{52}
	Every Banach space $E$ with Szlenk index at most $\omega$ satisfies $(*)$.
	Hence every nonempty weakly compact convex subset of $E$ has property $\mathcal{RF}^{\mathrm{inv}}_0(\mathcal{LR})$.
\end{proposition}

\begin{proof}
	Fix $0<2\delta<\epsilon$.
	Starting with the dual unit ball $K_0$, remove from $K_j$ all relatively weak$^*$ open sets of norm diameter at most $\delta$ to obtain $K_{j+1}$.
	By the Szlenk hypothesis and weak$^*$ compactness, $K_r=\varnothing$ for some finite $r$.
	For $n\ge1$ put $\Phi(x)=\max\{f(x)+j/n:0\le j<r,\ f\in K_j\}\ge\|x\|$.

	If $u_k\rightharpoonup0$ and $\|u_k\|\le1/n$, then $\limsup_k\Phi(x+u_k)\le\Phi(x)+\delta/n$.
	Indeed, choose maximizers $(f_k,j_k)$ and pass to a subnet realizing the limit superior with $j_k=j$ constant and $f_k\to f\in K_j$ weak$^*$.
	If $f\in K_{j+1}$, the limit is at most $f(x)+(j+1)/n\le\Phi(x)$.
	Otherwise $\|f_k-f\|\le\delta$ eventually, so $f_k(u_k)\le f(u_k)+\delta/n$ with $f(u_k)\to0$.

	In Definition~\ref{def:trees} take $D'=D$ and translate the tree of height $n$ to have root zero.
	Choose a branch along which $\Phi$ increases by at most $2\delta/n$ per step.
	Its leaf has norm at most $\Phi(0)+2\delta\le r/n+2\delta<\epsilon$ for large $n$.
	Now apply Corollary~\ref{cor:lr}.
\end{proof}

\leanref{ProductConditions}{36}In Theorem~\ref{thm:main} it therefore suffices that, in each factor, the closed span of every weakly convergent diametral sequence has the RNP or Szlenk index at most $\omega$.
The alternative may depend on the sequence, since either condition gives $(*)$ and Lemma~\ref{lem:flat-rnp} applies.

\leanref{SchurSums}{142}For $c_0$ the proof simplifies and extends to every $c_0$-sum $X=(\bigoplus_{i\in I}E_i)_{c_0}$ of spaces with the Schur property.
Indeed, for $u_k\rightharpoonup0$ in $X$ each coordinate converges to zero in norm.
Splitting off finitely many coordinates outside which $x$ is arbitrarily small gives
$$
	\limsup_k\|x+u_k\|\le\max\{\|x\|,\limsup_k\|u_k\|\}.
$$
Thus $\Phi(x)=\max\{1/n,\|x\|\}$ gives the branch estimate with $\Phi(0)=1/n$.
\leanref{SchurSums}{155}By Lemma~\ref{lem:permanence} and Corollary~\ref{cor:lr}, both conclusions of Proposition~\ref{prop:aus} hold for every space isomorphic to a closed subspace of $X$.

\subsection*{Direct sums}
We adapt Landes's argument for normal structure~\cite[Theorem~3]{Landes1984}.
For single mappings see also Wi\'{s}nicki~\cite[Theorem~4.5]{Wi2011}.
Let $G$ be the completion of $c_{00}(I)$ in a uniformly convex absolute norm with $\|e_i\|_G=1$, for instance $\ell_p(I)$ with $1<p<\infty$.
For Banach spaces $E_i$, $i\in I$, the sum $(\bigoplus_iE_i)_G$ carries the norm $\|x\|=\|v(x)\|_G$, where $v(x):=(\|P_ix\|)_i$ and $P_i$ are the coordinate projections.
In both the scalar and vector sums the coordinate injections are isometries, and the finite coordinate truncations converge in norm to each vector.
Indeed, these truncations are contractive by absoluteness, so convergence on finitely supported vectors extends by density.

\begin{lemma}\label{lem:sums}\leanref{AbsoluteSum}{67}
	If every $E_i$ satisfies $(*)$, then so does $(\bigoplus_iE_i)_G$.
	\leanref{LoneStar}{34}The same holds for $(\bigoplus_iE_i)_{\ell_1}$.
\end{lemma}

\begin{proof}
	Suppose that $(*)$ fails for a closed bounded convex $D$ in one of these sums $X$ and $\epsilon>0$, and put $M=\sup_{x\in D}\|x\|$.
	Finitely supported functionals are norming, so for $\delta>0$ some finitely supported $f$ of norm one defines a slice $D'=D\cap\{f>M-\delta\}$, and $\|Px\|>M-\delta$ on $D'$ for the projection $P$ onto the support of $f$.
	Hence $\|x-Px\|<\epsilon/12$ on $D'$ for small $\delta$: in $\ell_1$ by additivity of the norm, and for $G$ by uniform convexity, since $\|v(x)+v(Px)\|_G\ge2\|Px\|$.
	By Lemma~\ref{lem:permanence}, the finite sum $PX$ satisfies $(*)$; apply it to $P(D')$ with tolerance $\epsilon/6$, obtaining a slice $P(D')\cap\{f'>\alpha\}$.
	By Lemma~\ref{lem:permanence}, its preimage in $D'$, an intersection of $D$ with two open half-spaces, contains arbitrarily tall trees with steps at most $1/n$ and all leaves at distance at least $\epsilon/3$ from the root.
	Under $P$ such a tree has a leaf within $\epsilon/6$ of its root, and the two tails add less than $\epsilon/6$, a contradiction.
\end{proof}

\leanref{LoneStar}{43}By Proposition~\ref{prop:aus} and Lemmas~\ref{lem:permanence} and~\ref{lem:sums}, Corollary~\ref{cor:lr} applies to $\ell_1(c_0)$ under every equivalent norm.

The Schur hypothesis in the $c_0$-sum argument cannot in general be replaced by $(*)$.
\leanref{ExampleRows}{88}Indeed, $X=(\bigoplus_{n\ge1}\ell_1^n(c_0))_{c_0}$ fails $(*)$.
In any slice of its unit ball choose $x$ supported on finitely many rows.
For every sufficiently large $n$ the $n$th row of $x$ vanishes.
Build a tree of height $n$ rooted at $x$ by adding at level $j$ the weakly null increments $e_k/n$, $k\ge1$, in the $j$th copy of $c_0$ in that row.
The tree lies in the unit ball, every leaf is at distance one from $x$, and we can prune the tree into the slice.
\leanref{SchurNecessity}{67}Extending each row by zeros embeds $X$ isometrically into $c_0(\ell_1(c_0))$, so this space also fails $(*)$ by Lemma~\ref{lem:permanence}.

\begin{proposition}\label{prop:nsr-sums}\leanref{SumNormalStructure}{31}
	Let $A$ be a weakly compact convex subset of $(\bigoplus_{i\in I}E_i)_G$.
	Suppose that every $P_iA$ has $\NSstar$, as when each $E_i$ satisfies $(*)$ or has weak normal structure.
	Then $A$ has $\NSstar$ and, if $A$ is nonempty, property $\mathcal{RF}^{\mathrm{inv}}_0(\mathcal{LR})$.
	\leanref{ProductFactors}{194}The retraction conclusion also holds for finite sums with the maximum norm.
\end{proposition}

\begin{proof}
	Let $K\subseteq A$ be nonempty, closed and convex with a flat profile of value $r$ along $\omega$.
	For $y,z\in K$, the norms of $v(a-y)$, $v(a-z)$ and their mean tend to $r$ along $\omega$, by comparison with $\|a-(y+z)/2\|$.
	Uniform convexity gives $v(a-y)-v(a-z)\to0$ along $\omega$.
	Thus each $P_iK$ has a flat profile along $P_i\omega$, so $X_i:=V(P_iK)$ satisfies $(*)$ by Lemma~\ref{lem:flat-rnp}.
	By Lemmas~\ref{lem:sums} and~\ref{lem:permanence} so does $V(K)\subseteq(\bigoplus_iX_i)_G$.
	Apply Lemma~\ref{lem:flat-rnp} and Corollary~\ref{cor:lr}.

	For the maximum norm apply Theorem~\ref{thm:main} to the single set $A$ with $W=T_d$ and $L$ the inclusion of $\prod_iP_iA$.
\end{proof}

The next examples show that Theorem~\ref{thm:main} applies beyond sets with $\NSstar$ and that its countable covers cannot be replaced by finite ones.

\begin{example}\label{ex:nsr}
	The set $H=\overline{\operatorname{co}}\{0,e_1,e_2,\ldots\}$ of nonnegative sequences in $c_0$ with sum at most one is weakly compact, since the unit vectors are weakly null.
	Each $y\in H$ is diametral, since $\diam H=1$ and $\|y-e_n\|_\infty\ge1-y_n$.
	\leanref{ExampleSimplex}{58}Thus $H$ lacks normal structure, although $c_0$ satisfies $(*)$ by Proposition~\ref{prop:aus}.

	\leanref{ExampleSum}{221}Let $E$ be a separable real Banach space containing a nonempty weakly compact convex set $K_0$ with a fixed point free nonexpansive self-map.
	Alspach~\cite{Alspach1981} constructed such a set in $L_1[0,1]$.
	By Corollary~\ref{cor:lr} applied to the positive powers of the map, $E$ fails $(*)$.
	Let $K$ be the closed convex hull of $0$ and a norm null sequence with dense linear span in $E$, scaled so that $\diam K\le1$.
	Since $K$ is norm compact, it has normal structure.

	Hence $C=H\times K\subseteq c_0\oplus_2E$ has $\NSstar$ by Proposition~\ref{prop:nsr-sums}, while $H\times\{0\}$ shows that $C$ lacks normal structure and $V(C)=c_0\oplus_2E$ fails $(*)$.
	In $c_0\oplus_\infty E$ every point of $C$ is diametral, so $C$ loses $\NSstar$ but keeps $\mathcal{RF}^{\mathrm{inv}}_0(\mathcal{LR})$ by Proposition~\ref{prop:nsr-sums}.
\end{example}

\begin{example}\label{ex:cover}\leanref{ParamNoFiniteCover}{173}
	Take $H$, $E$ and $K_0$ as in Example~\ref{ex:nsr}, now allowing $E$ to be nonseparable.
	Translate and scale $K_0$ so that it contains $0$ and lies in the unit ball, and put $C=H\times\prod_{j\ge1}2^{-j}K_0$ in $c_0\oplus_1c_0(E)$.
	The uniform tail bound makes $C$ weakly compact.
	Consider the semigroup of positive powers of the map $T$ given by
	$$
		G_i(v)=\tfrac14\bigl(v_{i+1}-\sup_{k\ne i+1}v_k\bigr)_+,\qquad
		T(v,w)=\bigl(G(v),(\min\{1,2^j\|G(v)\|_\infty\}w_j)_j\bigr).
	$$
	Since $G$ is $1/2$-Lipschitz and $\|w_j\|\le2^{-j}$, the second component changes by at most $\|w-w'\|+\|v-v'\|_\infty/2$, so $T$ is nonexpansive.
	At most one entry of $v$ survives and it moves left, so $C=\bigcup_{n\ge1}(T^n)^{-1}(\{0\})$.
	This is a countable cover as in Theorem~\ref{thm:main} with $m=1$ and $B_1=\{0\}$.

	Suppose a finite cover uses only powers $T^k$ with $k\le N$, and extend each $W$ to the closure of its domain.
	Fix $v=e_{N+1}$ and vary only $w_{2N}$, which these powers preserve, since $\|G^k(v)\|_\infty=4^{-k}$ for $k\le N$.
	By Baire's theorem one of these closures contains a homothetic copy $K'$ of $K_0$ in the component $w_{2N}$.
	Let $P$ reset all other components to their values on $K'$.
	Then $PLW=PT^k$ is the identity on $K'$, so every nonexpansive self-map $\tau$ of $K'$ factors as $\tau=(PL)(W\tau)$.
	Apply Theorem~\ref{thm:main} to the positive powers of $\tau$ with the single piece $K'$.
	Every such $\tau$ would have a fixed point, contrary to the choice of $K_0$.
\end{example}

Example~\ref{ex:nsr} shows that $\NSstar$ need not pass to sums with the maximum norm.
We now determine which absolute norms preserve it in finite sums.
For an absolute norm $N$ on $\mathbb R^m$ we write $(\bigoplus_{i=1}^m E_i)_N$ for the product with norm $N(\|x_1\|,\ldots,\|x_m\|)$.

\begin{proposition}[Absolute norms]\label{prop:absolute-norms}\leanref{AbsoluteNormsEquivalence}{140}
	Let $N$ be an absolute norm on $\mathbb R^m$, $m\ge1$.
	Then $N$ is strictly convex if and only if, for all real Banach spaces $E_1,\ldots,E_m$, every weakly compact convex set $A\subseteq(\bigoplus_{i=1}^m E_i)_N$ whose coordinate projections have $\NSstar$ has $\NSstar$.
\end{proposition}

\begin{proof}
	If $N$ is strictly convex, it is uniformly convex by finite dimensionality, so Proposition~\ref{prop:nsr-sums} applies after normalizing the coordinate axes and rescaling the $E_i$.

	Otherwise, by taking a subsegment in a single orthant and reflecting coordinates, we obtain
	$$
		a+sb\in[0,\infty)^m,\qquad N(a+sb)=1\qquad(0\le s\le1),
	$$
	with $b\ne0$.
	Reversing the segment if necessary, assume $b_j>0$ for some $j$.
	Recall that the separable space $X=(\bigoplus_{n\ge1}\ell_1^n(c_0))_{c_0}$ fails $(*)$.
	Put $F=X\oplus_\infty\mathbb R$ and $\tau(x,t)=t$.
	Choose a dense sequence $(u_n)_{n\ge1}$ in the unit ball of $X$ with $u_1=0$.
	The closed convex hull $K$ of $0$ and the points $2^{-n}(u_n,1)$ is norm compact, spans a dense subspace of $F$ and satisfies $\|w\|=\tau(w)\le1/2$ for $w\in K$.
	Write $c$ for the space of convergent sequences with the supremum norm and $\mathbf 1=(1,1,\ldots)$.

	Use the same $w\in K$ in every coordinate, put $t=\tau(w)$ and let $y_1,\ldots,y_m$ vary independently in $H$.
	Let $A$ consist of all points with coordinates
	$$
		x_i=
		\begin{cases}
			-b_it\mathbf 1+(a_i+2b_it)y_i\in c, & b_i\le0,\\
			(a_i y_i,b_i w)\in c_0\oplus_1 F, & b_i>0.
		\end{cases}
	$$
	This set is weakly compact as a weakly continuous image of $K\times H^m$.
	It is convex since $\tau$ is linear and $rH+sH=(r+s)H$ for $r,s\ge0$, with $a_i+2b_it\ge a_i+b_i\ge0$ when $b_i\le0$.

	For $b_i\le0$, the projection $P_iA$ has $\NSstar$ since $c$ is isomorphic to $c_0$.
	For $b_i>0$, let $B\subseteq P_iA=a_iH\times b_iK$ be nonempty, closed and convex with a flat profile along $\omega$, and let $(z_0,u_0)\in B$ be the weak limit of $\omega$.
	Along $\omega$ the second coordinates $u'$ converge to $u_0$ in norm by compactness of $b_iK$.
	For the first coordinates $z'$, splitting off finitely many entries in $c_0$ gives, for $z\in c_0$,
	$$
		\lim_\omega\|z'-z\|_\infty
		=\max\{\|z_0-z\|_\infty,\lim_\omega\|z'-z_0\|_\infty\}.
	$$
	Comparing the profile at $(z,u)\in B$ and at $(z_0,u_0)$ gives $\|u-u_0\|=0$.
	Thus $V(B)$ embeds isometrically into $c_0$, and $P_iA$ has $\NSstar$ by Lemma~\ref{lem:flat-rnp}.

	For $x,x'\in A$ with parameters $t,t'$ we have $\|x_i-x'_i\|\le a_i+b_i(t+t')$.
	Indeed, for $b_i\le0$ the entries of $x_i$ lie in $[-b_it,a_i+b_it]$, and for $b_i>0$ use $\diam H=1$ and $\|w\|=t$.
	Since $t+t'\le1$, monotonicity of $N$ gives $\diam A\le1$.
	Let $x^{(n)}$ correspond to $w=0$ and $y_i=e_n$ for every $i$.
	For fixed $x\in A$, looking at the $n$th entry and using the upper bound with $t'=0$ gives $\|x_i-x_i^{(n)}\|\to a_i+b_it$ for each $i$.
	Hence $\|x-x^{(n)}\|\to N(a+tb)=1$ and every point of $A$ is diametral.

	Finally, setting all $y_i=0$ gives a bounded linear map of $w\in F$ into $V(A)$, since $K$ spans a dense subspace and $0\in A$.
	Its $j$th coordinate $(0,b_jw)$ bounds it below.
	Thus $V(A)$ contains an isomorphic copy of $X$ and fails $(*)$ by Lemma~\ref{lem:permanence}.
	Consequently $A$ fails $\NSstar$.
\end{proof}

\section{Lipschitz curves and the Radon--Nikod\'ym property}
\label{sec:curves}

We first characterize dentability by the variation of curves with prescribed slopes.
We then ask what happens when the values of the curves are confined to a closed convex set $C$.
For whole spaces the characterization of the RNP by differentiability of Lipschitz curves is classical (see~\cite[Proposition~2.10 and Remark~2.11]{BatesEtAl1999}).
For a closed convex set without the RNP, Qian~\cite[Theorem~1]{Qian1994} constructed a nowhere differentiable Lipschitz curve with all difference quotients in the set.
When the curve itself must lie in $C$, the relevant property is the RNP of $V(C)$.
\leanref{CompactWithoutRNP}{138}This can fail even for norm compact $C$, as the set $K$ in Example~\ref{ex:nsr} with $E=L_1[0,1]$ shows.

Curves are defined on $[0,1]$, and derivatives are taken in norm, one-sided at the endpoints.
A \emph{loop} based at $p$ is a curve with both endpoint values equal to $p$.
We equip continuous curves with the uniform metric and write $\Var$ for total variation.
A nonempty family of curves is \emph{stable in variation} if for every $\epsilon>0$ it has a nonempty relatively open subset in which any two curves satisfy $\Var(\eta-\gamma)<\epsilon$.

If a nonempty bounded subset $D$ of a real Banach space is not dentable, then by separation there is $\epsilon>0$ with
\begin{equation}\label{eq:nondentable}
	v\in\overline{\operatorname{co}}\{u\in D:\|u-v\|\ge\epsilon\}\qquad(v\in D).
\end{equation}

\begin{lemma}[Dentability and variation]\label{lem:slopes}\leanref{DentabilityVariation}{329}
	A nonempty bounded subset $D$ of a real Banach space is dentable if and only if the family $\mathcal R(D)$ of piecewise affine curves starting at $0$ with all slopes in $D$ is stable in variation.
\end{lemma}

\begin{proof}
	Put $M=\diam D$.
	If $D$ is dentable and $\epsilon>0$, choose a slice $D'$ of $D$ with $\diam D'<\epsilon$, a point $p\in D'$ and a continuous affine function $h$ with $\sup_Dh=1$ and $h\le0$ on $D\setminus D'$.
	Then $\|v-p\|\le\epsilon+(1-h(v))M$ for $v\in D$, and averaging over the slopes of $\gamma\in\mathcal R(D)$ gives
	$$
		\Var(\gamma-\gamma_p)\le\epsilon+(1-h(\gamma(1)))M,\qquad\gamma_p(t)=tp.
	$$
	Since $\sup_Dh=1$, the right side is less than $2\epsilon$ on a nonempty relatively open subset of $\mathcal R(D)$, in which any two curves differ by less than $4\epsilon$ in variation.

	Conversely, suppose that~\eqref{eq:nondentable} holds, and let $\gamma\in\mathcal R(D)$ and $\delta>0$.
	Subdivide $[0,1]$ into intervals $I$ with $|I|M\le\delta$ on which $\gamma$ is affine.
	Approximate the slope $v$ of $\gamma$ on $I$ within $\delta$ by a convex combination $\sum_i\lambda_iv_i$ of points $v_i\in D$ with $\|v_i-v\|\ge\epsilon$, and let $\eta\in\mathcal R(D)$ have on $I$ the slopes $v_i$ in succession for times $\lambda_i|I|$.
	Then $\eta$ differs from $\gamma$ by at most $\delta$ at the subdivision points and by at most $2\delta$ everywhere, while $\Var(\eta-\gamma)\ge\epsilon$.
	Hence $\mathcal R(D)$ is not stable in variation.
\end{proof}

\leanref{DentabilityVariation}{335}Thus a real Banach space has the RNP if and only if $\mathcal R(D)$ is stable in variation for each of its nonempty bounded subsets $D$.

For bounded $C$, the equivalence of \textup{(i)} and \textup{(ii)} below was also obtained independently by Goel~\cite[Proposition~B.1]{Goel2026}.
In the absence of the RNP his construction gives a Lipschitz curve in $C$ with no derivative on $[0,1)$.
Both constructions use finite linear combinations of differences of points of $C$ to keep the curve in $C$.
Here we adapt Qian's subdivision argument to obtain both a criterion in terms of variation and loops with a prescribed base point.

\begin{proposition}[Lipschitz curves in a convex set]\label{prop:curves-in-c}\leanref{BasedLoops}{346}
	For a nonempty closed convex subset $C$ of a real Banach space the following are equivalent.
	\begin{enumerate}
		\item[\textup{(i)}] $V(C)$ has the RNP.
		\item[\textup{(ii)}] Every Lipschitz curve in $C$ is differentiable almost everywhere.
		\item[\textup{(iii)}] Every $1$-Lipschitz loop in $C$ is differentiable at some point.
		\item[\textup{(iv)}] Every nonempty family of curves in $C$ with a common Lipschitz constant is stable in variation.
	\end{enumerate}
	\leanref{BasedLoops}{336}If these conditions fail, then for every $p\in C$ there are a nowhere differentiable $1$-Lipschitz loop in $C$ based at $p$ and a family of piecewise affine $1$-Lipschitz loops in $C$ based at $p$ that is not stable in variation.
\end{proposition}

\begin{proof}
	\emph{Step 1: consequences of the RNP.}
	Suppose that (i) holds.
	The secant slopes of a Lipschitz curve $\gamma$ in $C$ over the dyadic intervals of length $2^{-n}$ form a bounded martingale in $V(C)$, which converges in $L^1$ to some $f_\gamma$ by~\cite[Theorem~2.5]{Pisier}.
	Thus $\gamma(t)-\gamma(0)=\int_0^tf_\gamma(u)\,du$, first for dyadic $t$ and then for all $t$ by continuity.
	Lebesgue's differentiation theorem gives (ii), and hence (iii).

	The uniform closure $\mathcal R$ of a family as in (iv) is a complete metric space of Lipschitz curves in $C$.
	On $\mathcal R$ the map $\gamma\mapsto f_\gamma\in L^1$ is a pointwise limit of continuous maps, given by the secant slopes, so it has a point of continuity by Baire's theorem.
	Since $\Var(\eta-\gamma)\le\|f_\eta-f_\gamma\|_{L^1}$ and the family is dense in $\mathcal R$, this gives (iv).

	\emph{Step 2: slopes.}
	Suppose from now on that $V(C)$ fails the RNP.
	By the end of Section~\ref{sec:prelim} there is a sequence $x_n\to x_1$ in $C$ such that the closure $Y$ of $Z:=\operatorname{span}\{x_n-x_1:n\ge1\}$ fails the RNP.
	By translation and scaling choose a nondentable set $M\subseteq Y$ that contains $0$ and lies in the ball of radius $1/2$, and $\epsilon>0$ such that~\eqref{eq:nondentable} holds for $M$ with $3\epsilon$ in place of $\epsilon$.
	Then $3\epsilon\le1/2$, so $D:=\{v\in Z:\dist(v,M)<\epsilon\}$ lies in the unit ball.
	As in~\cite[Lemma~2.4]{Pisier}, every $v\in D$ is an exact convex combination
	\begin{equation}\label{eq:exact-average}
		v=\sum_i\lambda_iq_i,\qquad q_i\in D,\quad\|q_i-v\|>\epsilon.
	\end{equation}
	Indeed, choose $a\in M$ with $\|v-a\|<\epsilon$, then a convex combination $\sum_i\lambda_ia_i$ close to $a$ of points $a_i\in M$ with $\|a_i-a\|\ge3\epsilon$, and then $u_i\in Z$ close to $a_i$.
	Put $q_i=u_i+v-\sum_j\lambda_ju_j$.
	If the approximations are close enough, then $\|q_i-a_i\|<\epsilon$, and~\eqref{eq:exact-average} follows.

	\emph{Step 3: loops.}
	Let $C_+\subseteq C$ be the convex set of all sums $\sum_na_nx_n$ with $a_n>0$ and $\sum_na_n=1$.
	For $y\in C_+$ and $z\in Z$ we have $y+\theta z\in C_+$ for all sufficiently small $\theta\ge0$, since only finitely many coefficients change.
	Fix $b\in C_+$, and let $\mathcal L$ be the family of piecewise affine loops in $C_+$ based at $b$ with all slopes in $D$.
	It contains the constant loop since $0\in D$.

	Given $\gamma\in\mathcal L$, fix a representation~\eqref{eq:exact-average} of each of its finitely many slopes.
	Subdivide $[0,1]$ into intervals $I$ of length at most $\delta$ on which $\gamma$ is affine.
	Let $\eta$ start at $b$ and have on $I$ the slopes $q_i$ that represent the slope of $\gamma$, in succession for times $\lambda_i|I|$, and call the endpoints of the resulting affine pieces the nodes of $\eta$.
	Then $\eta=\gamma$ at the endpoints of the intervals $I$, so $\|\eta-\gamma\|_\infty\le2\delta$, while $\Var(\eta-\gamma)>\epsilon$.
	Moreover, $\eta\in\mathcal L$ for small $\delta$.
	Indeed, its values at the nodes in $I$ are $\gamma(t_I)+|I|z$, where $t_I$ is the left endpoint of $I$ and $z=\sum_{i\le k}\lambda_iq_i$ runs through a finite subset of $Z$ independent of $\delta$.
	For small $\delta$ the translations by $|I|z$ map the finitely many vertices of $\gamma$, and hence all its values, into $C_+$.
	Thus $\mathcal L$ is not stable in variation.

	\emph{Step 4: a nowhere differentiable loop.}
	As in~\cite[Theorem~1]{Qian1994}, we iterate.
	Starting with the constant loop, apply the construction of Step~3 successively with $\delta\to0$, keeping all earlier nodes among the endpoints of the new intervals $I$.
	The loops obtained are $1$-Lipschitz, and their values at each node are eventually constant.
	Since the nodes are dense, the loops converge uniformly to a $1$-Lipschitz loop $\gamma$ in $C$ based at $b$.
	Every $t\in[0,1]$ lies in arbitrarily short intervals $I$ and, within each of them, in a piece $J\subseteq I$ on which the new loop has one of the slopes $q_i$.
	The secant slopes of $\gamma$ over $I$ and $J$ differ by more than $\epsilon$, since all their endpoint values are preserved.
	If $\gamma$ were differentiable at $t$, both slopes would converge to $\gamma'(t)$ as $|I|\to0$, by splitting each secant at $t$.

	\emph{Step 5: the base point.}
	Let $p\in C$, and choose $b\ne p$ in Step~3.
	Extend each $\gamma\in\mathcal L$ to a loop based at $p$ that runs along the segment from $p$ to $b$ on $[0,1/3]$, along $\gamma$ on $[1/3,2/3]$ and back on $[2/3,1]$.
	A fixed homothety of $C$ with center $p$ makes all these loops $1$-Lipschitz, and by Step~3 the resulting family is not stable in variation.

	For the loop $\gamma$ of Step~4 and $\alpha>0$ consider the loop
	$$
		t\mapsto p+\alpha s(2+\sin\log s)(\gamma(t)-p),\qquad s=t(1-t),
	$$
	with the value $p$ at the endpoints.
	Its scalar factor is Lipschitz, and it is smooth and positive on $(0,1)$.
	Hence for small $\alpha$ the loop is $1$-Lipschitz, lies in $C$ and is not differentiable at any $t\in(0,1)$.
	At the endpoints its difference quotients oscillate since $b\ne p$.
	Thus (iii) and (iv) fail.
\end{proof}

For a nonempty weakly compact convex set $C$ with closed real linear span $Z$, Goel~\cite[Section~1 and Proposition~B.1]{Goel2026} considers four conditions.
They are \textup{(a)} reflexivity of $Z$, \textup{(b)} dentability of every nonempty bounded subset of $Z$, \textup{(c)} the RNP of $Z$ and \textup{(d)} differentiability on a set of positive measure for each Lipschitz curve in $C$.
\leanref{GoelConditions}{44}Conditions (b)--(d) are equivalent to the RNP of $V(C)$, since the two spans differ by at most one dimension and (d) lies between \textup{(ii)} and \textup{(iii)} of Proposition~\ref{prop:curves-in-c}.
Condition (a) implies (c)~\cite[Corollary~2.11]{Pisier}.
\leanref{GoelConditions}{208}Since realification preserves the weak topology, Corollary~\ref{cor:lr} and Remark~\ref{rem:retracts} recover the conclusions of Goel's Theorem~1.1 in all four cases.

\leanref{ExampleCurve}{187}All four conditions fail for the simplex $H$ of Example~\ref{ex:nsr}, although $c_0$ satisfies $(*)$.
Indeed, the functions $\gamma_k(t)=\dist(t,2^{-k}\mathbb Z)\le2^{-k-1}$, $k\ge1$, define a $1$-Lipschitz curve $\gamma\colon[0,1]\to H$.
Off the dyadic rationals $|\gamma_k'(t)|=1$ for every $k$, precluding a derivative in $c_0$.

For a left reversible action on a nontrivial minimal set, Goel~\cite[Theorem~7.3]{Goel2026} constructed a $1$-Lipschitz curve differentiable only on a null set.
As he observes after the proof, his Proposition~B.1 also gives a curve with no derivative on $[0,1)$.
We localize the obstruction to the closed convex hull of the image of any nonempty relatively norm-open subset and obtain loops based at arbitrary points of this hull.

\begin{corollary}[Loops in minimal sets]\label{cor:minimal-loops}\leanref{MinimalLoops}{83}
	Let $(T_s)_{s\in S}$ be a nonexpansive representation of a left reversible semigroup $S$ on a minimal weakly compact convex set $C$ with more than one point.
	Let $d\in S$, let $W\subseteq C$ be nonempty and relatively norm open, and put $C'=\overline{\operatorname{co}}\,T_d(W)$.
	Then $C'$ fails $\NSstar$ and $V(C')$ fails $(*)$.
	For every $p\in C'$ there is a nowhere differentiable $1$-Lipschitz loop in $C'$ based at $p$.
\end{corollary}

\begin{proof}
	Choose $c\in W$ and $0<\lambda\le1$ such that $h(x)=(1-\lambda)c+\lambda x$ maps $C$ into $W$.
	Put $U=T_dh$ and $B=\overline{\operatorname{co}}\,U(C)\subseteq C'$.
	By~\eqref{eq:image-profile}, $B$ has a flat profile along the image under $U$ of any $\nu\in L_d$.
	Since $\operatorname{rad}(C)>0$, Lemma~\ref{lem:increments} shows that $V(B)$ fails $(*)$.
	Thus $C'$ fails $\NSstar$ by Lemma~\ref{lem:flat-rnp}, and $V(C')$ fails $(*)$ by Lemma~\ref{lem:permanence}.
	In particular $V(C')$ fails the RNP, so Proposition~\ref{prop:curves-in-c} gives the loops.
\end{proof}

\leanref{MinimalLoops}{96}After adjoining an identity to $S$, we may take $T_d=\operatorname{id}_C$ and $W=C$, so $C$ contains such loops based at each of its points.

Can the fixed point and conditional fixed point properties replace $\NSstar$ in Corollary~\ref{cor:lr}, as in the problems of Bruck and Lau~\cite{Bruck1974,Lau2010}?


\begin{thebibliography}{99}
\bibitem{Alspach1981}
D.~E. Alspach,
\emph{A fixed point free nonexpansive map},
Proc. Amer. Math. Soc. \textbf{82} (1981), 423--424.
\href{https://doi.org/10.1090/S0002-9939-1981-0612733-0}{doi:10.1090/S0002-9939-1981-0612733-0}.

\bibitem{Barroso2026}
C.~S. Barroso,
\emph{Every Banach space isomorphic to $c_0$ has the weak fixed point property},
preprint, 2026.
\href{https://arxiv.org/abs/2612.09234}{arXiv:2612.09234}.

\bibitem{BassetLancienProchazka2026}
E.~Basset, G.~Lancien and A.~Proch\'azka,
\emph{On metric characterizations of tree and fragmentability indices of Banach spaces},
preprint, 2026.
\href{https://arxiv.org/abs/2605.28311v1}{arXiv:2605.28311v1}.

\bibitem{BatesEtAl1999}
S.~Bates, W.~B. Johnson, J.~Lindenstrauss, D.~Preiss and G.~Schechtman,
\emph{Affine approximation of Lipschitz functions and nonlinear quotients},
Geom. Funct. Anal. \textbf{9} (1999), 1092--1127.
\href{https://arxiv.org/abs/math/9711206v2}{arXiv:math/9711206v2}.

\bibitem{Borz2026}
S.~Borzdy\'{n}ski,
\emph{Lau's fixed point problem for elementary amenable groups and finite left amenable semigroups},
preprint, 2026.
\href{https://arxiv.org/abs/2611.19666}{arXiv:2611.19666}.

\bibitem{Bruck1974}
R.~E. Bruck, Jr.,
\emph{A common fixed point theorem for a commuting family of nonexpansive mappings},
Pacific J. Math. \textbf{53} (1974), 59--71.
\href{https://doi.org/10.2140/pjm.1974.53.59}{doi:10.2140/pjm.1974.53.59}.

\bibitem{CauseyFovelleLancien}
R.~M. Causey, A.~Fovelle and G.~Lancien,
\emph{Asymptotic smoothness in Banach spaces, three-space properties and applications},
Trans. Amer. Math. Soc. \textbf{376} (2023), 1895--1928.
\href{https://arxiv.org/abs/2110.06710v2}{arXiv:2110.06710v2}.

\bibitem{Cohn2026}
H.~Cohn,
\emph{The technical debt of AI-generated mathematics},
guest post on T.~Tao's blog \emph{What's New}, 15 September 2026.
\href{https://terrytao.wordpress.com/2026/09/15/the-technical-debt-of-ai-generated-mathematics/}{Online article}.

\bibitem{ExactRNP2026}
\emph{Reading OpenAI's fixed-point argument in reflexive Banach spaces: Ordered trees, finite switching, and an RNP extension},
Exact Mathematics with AI, Expository Note, version~1, 16 October 2026.
\href{https://exactmathematics.org/topics/fixed-points-reflexive-banach-spaces/fixed-points-reflexive-banach-spaces-v1.pdf}{Version~1 PDF}.

\bibitem{GodefroyKaltonLancien2001}
G.~Godefroy, N.~J. Kalton and G.~Lancien,
\emph{Szlenk indices and uniform homeomorphisms},
Trans. Amer. Math. Soc. \textbf{353} (2001), 3895--3918.
\href{https://doi.org/10.1090/S0002-9947-01-02825-2}{doi:10.1090/S0002-9947-01-02825-2}.

\bibitem{Goel2026}
D.~Goel,
\emph{Bruck's (1974) common fixed point problem solved in reflexive Banach spaces},
preprint, version~3, 24 December 2026.
\href{https://doi.org/10.5281/zenodo.25565869}{doi:10.5281/zenodo.25565869}.

\bibitem{HindmanStrauss}
N. Hindman and D. Strauss,
\emph{Algebra in the Stone--\v{C}ech Compactification:
Theory and Applications},
2nd ed., De Gruyter, Berlin, 2012.

\bibitem{HolmesLau1972}
R.~D. Holmes and A.~T.-M. Lau,
\emph{Non-expansive actions of topological semigroups and fixed points},
J. London Math. Soc. (2) \textbf{5} (1972), 330--336.
\href{https://doi.org/10.1112/jlms/s2-5.2.330}{doi:10.1112/jlms/s2-5.2.330}.

\bibitem{Karlovitz1976}
L.~A. Karlovitz,
\emph{Existence of fixed points of nonexpansive mappings in a space without normal structure},
Pacific J. Math. \textbf{66} (1976), 153--159.
\href{https://doi.org/10.2140/pjm.1976.66.153}{doi:10.2140/pjm.1976.66.153}.

\bibitem{Landes1984}
T.~Landes,
\emph{Permanence properties of normal structure},
Pacific J. Math. \textbf{110} (1984), 125--143.
\href{https://doi.org/10.2140/pjm.1984.110.125}{doi:10.2140/pjm.1984.110.125}.

\bibitem{Lau2010}
A.~T.-M. Lau,
\emph{Normal structure and common fixed point properties for semigroups of nonexpansive mappings in Banach spaces},
Fixed Point Theory Appl. \textbf{2010} (2010), Article ID 580956.
\href{https://doi.org/10.1155/2010/580956}{doi:10.1155/2010/580956}.

\bibitem{LauTakahashi2001}
A.~T.-M. Lau and W.~Takahashi,
\emph{Fixed point and non-linear ergodic theorems for semigroups of non-linear mappings},
in: W.~A. Kirk and B.~Sims (eds.), \emph{Handbook of Metric Fixed Point Theory},
Kluwer, Dordrecht, 2001, 517--555.
\href{https://doi.org/10.1007/978-94-017-1748-9_15}{doi:10.1007/978-94-017-1748-9\_15}.

\bibitem{LaZh2018}
A.~T.-M. Lau and Y.~Zhang,
\emph{Fixed point properties for semigroups of nonexpansive mappings on convex sets in dual Banach spaces},
Ann. Univ. Paedagog. Crac. Stud. Math. \textbf{17} (2018), 67--87.
\href{https://doi.org/10.2478/aupcsm-2018-0007}{doi:10.2478/aupcsm-2018-0007}.

\bibitem{LauZhang2020}
A.~T.-M. Lau and Y.~Zhang,
\emph{Algebraic and analytic properties of semigroups related to fixed point properties of non-expansive mappings},
Semigroup Forum \textbf{100} (2020), 77--102.
\href{https://doi.org/10.1007/s00233-019-10048-7}{doi:10.1007/s00233-019-10048-7}.

\bibitem{Mitchell1970}
T.~Mitchell,
\emph{Fixed points of reversible semigroups of nonexpansive mappings},
Kodai Math. Sem. Rep. \textbf{22} (1970), 322--323.
\href{https://doi.org/10.2996/kmj/1138846168}{doi:10.2996/kmj/1138846168}.

\bibitem{OpenAI2026}
OpenAI,
\emph{Fixed points of nonexpansive maps in reflexive Banach spaces},
preprint, 24 September 2026.
\href{https://github.com/openai/math/tree/main/preprints/Fixed-Points-of-Nonexpansive-Maps-in-Reflexive-Banach-Spaces-September-24-2026}{Version of 24 September 2026}.

\bibitem{Pisier}
G.~Pisier,
\emph{Martingales in Banach spaces (in connection with type and cotype)},
IHP course notes, version of 9 February 2011.
\href{https://webusers.imj-prg.fr/~gilles.pisier/ihp-pisier.pdf}{Course notes}.

\bibitem{Qian1994}
S.~Qian,
\emph{Nowhere differentiable Lipschitz maps and the Radon--Nikod\'ym property},
J. Math. Anal. Appl. \textbf{185} (1994), 613--616.
\href{https://doi.org/10.1006/jmaa.1994.1271}{doi:10.1006/jmaa.1994.1271}.

\bibitem{Saeidi2012}
S.~Saeidi,
\emph{Nonexpansive retractions and fixed point properties},
J. Math. Anal. Appl. \textbf{391} (2012), 99--106.

\bibitem{Wi2011}
A.~Wi\'{s}nicki,
\emph{On the fixed points of nonexpansive mappings in direct sums of Banach spaces},
Studia Math. \textbf{207} (2011), 75--84.
\href{https://doi.org/10.4064/sm207-1-5}{doi:10.4064/sm207-1-5}.

\bibitem{Wi2020}
A.~Wi\'{s}nicki,
\emph{Around the nonlinear Ryll-Nardzewski theorem},
Math. Ann. \textbf{377} (2020), 267--279.
\href{https://arxiv.org/abs/1903.12123v2}{arXiv:1903.12123v2}.

\bibitem{Wisnicki2024}
A.~Wi\'{s}nicki,
\emph{Radon--Nikod\'ym property and Lau's conjecture},
Proc. Amer. Math. Soc. \textbf{152} (2024), 3971--3976.
\href{https://doi.org/10.1090/proc/16884}{doi:10.1090/proc/16884}.

\bibitem{Wisnicki2026}
A.~Wi\'{s}nicki,
\emph{Fixed point properties of amenable semigroups and nonlinear ergodic theorems},
Qual. Theory Dyn. Syst. \textbf{25} (2026), article~60.
\href{https://doi.org/10.1007/s12346-026-01485-1}{doi:10.1007/s12346-026-01485-1}.

\bibitem{Wisnicki2026b}
A.~Wi\'{s}nicki,
\emph{Minimizing the variance: from invariant measures to fixed points},
preprint, 2026.
\href{https://arxiv.org/abs/2612.23513}{arXiv:2612.23513}.

\end{thebibliography}
\end{document}